\documentclass[11pt]{article}
\PassOptionsToPackage{hyphens}{url}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,longtable,array}
\newtheorem{theorem}{Theorem}
\newtheorem{conjecture}{Conjecture}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}

\numberwithin{equation}{section}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{11,95,165}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=linkblue]{hyperref}
\hypersetup{pdftitle={The generalized quadratic inequality for permanents through order five},pdfauthor={Yair Lavi}}
\newlength{\tablewidth}
\title{The generalized quadratic inequality\\for permanents through order five}
\author{Yair Lavi}
\date{10 December 2026}
\begin{document}
\maketitle

\begin{abstract}

We introduce the following generalized quadratic conjecture. Let \(A=(A_{ij})\) and \(B=(B_{ij})\) be complex Hermitian positive semidefinite matrices of the same order \(n\ge1\), let \(H\) be a subgroup of the symmetric group \(S_n\), and let \(\chi\) be an irreducible character of \(H\). For \(\sigma\in S_n\), write \(A_\sigma=\prod_{i=1}^n A_{i,\sigma(i)}\) and \(B_\sigma=\prod_{i=1}^n B_{i,\sigma(i)}\). Thus \(\operatorname{per}A=\sum_{\sigma\in S_n}A_\sigma\), and similarly for \(B\). We conjecture
\[
 \det A\det B\le
 \frac1{|H|}\sum_{\sigma\in S_n}\sum_{u,v\in H}
 \overline{\chi(u)\chi(v)}\,A_\sigma B_{u\sigma^{-1}v}
 \le\operatorname{per}A\operatorname{per}B.
\]
We prove the lower bound in every order and the upper bound for \(n\le5\). The mixed upper bound is equivalent to its self-form \(B=A\). The formulation contains Lieb's permanental-dominance conjecture, Chollet's inequality, and the author's quadratic conjecture as special cases. The proof uses the author's earlier order-four permanent-on-top theorem and full-group order-five quadratic theorem, together with eleven exact polynomial certificates.

\end{abstract}
\section{Introduction}\label{sec:1}

This paper studies a two-matrix quadratic inequality that contains Lieb's permanental-dominance conjecture, Chollet's inequality, and the author's full-group quadratic conjecture as special cases. We prove its determinant lower bound in every order and its permanent upper bound through order five.

For a positive integer \(n\), write \([n]=\{1,\ldots,n\}\) and let \(S_n\) be the symmetric group. Permutations are composed from right to left: \((st)(i)=s(t(i))\). Throughout, a positive semidefinite matrix (PSD matrix) is a complex Hermitian matrix \(A\) such that \(x^*Ax\ge0\) for every complex column vector \(x\). For a matrix \(A=(A_{ij})\) of order \(n\), put
\[
 A_\sigma=\prod_{i=1}^n A_{i,\sigma(i)},\qquad
 \operatorname{per}A=\sum_{\sigma\in S_n}A_\sigma.
\]
A subgroup \(H\le S_n\) acts on these same matrix labels; its embedding is part of the data. Let \(\chi\) be an irreducible complex character of \(H\), and put \(h=|H|\), \(d=\chi(1)\). For two matrices of the same order define
\begin{equation}\label{eq:1.1}
 C_{H,\chi}(A,B)=\frac1h\sum_{\sigma\in S_n}\sum_{u,v\in H}
       \overline{\chi(u)\chi(v)}\,A_\sigma B_{u\sigma^{-1}v}.
\end{equation}
For PSD inputs this expression is real, symmetric in \(A,B\), and nonnegative, as the formulation below shows.

\begin{conjecture}[generalized quadratic inequality, mixed form]\label{conjecture:1}
For every \(n\ge1\), every pair of complex Hermitian PSD matrices \(A,B\) of order \(n\), every embedded subgroup \(H\le S_n\), and every irreducible character \(\chi\) of \(H\),
\[
             \det A\det B\ \le\ C_{H,\chi}(A,B)\ \le\ \operatorname{per}(A)\operatorname{per}(B).
\]
\end{conjecture}

\subsection{The group-algebra formulation}\label{sec:1.1}

Put \(G=S_n\). The complex group algebra \(\mathbb C[G]\) consists of formal sums \(x=\sum_g x_g g\), with multiplication extending that of \(G\) linearly. Its identity is the identity permutation \(1\), its involution is \(x^*=\sum_g\overline{x_g}g^{-1}\), and its coefficient trace and inner product are
\[
 \tau(x)=x_1,\qquad \langle x,y\rangle=\tau(x^*y),\qquad
 \|x\|_2^2=\sum_g|x_g|^2.
\]
Inner products are conjugate-linear in the first argument. Left multiplication realizes the algebra faithfully on \(\ell^2(G)\), the functions on \(G\) with their Euclidean inner product. Its matrix trace is \(|G|\tau(x)\); in particular \(\tau(xy)=\tau(yx)\). Positivity and operator order in the algebra refer to this representation. Thus \(x\preceq y\) means that left multiplication by \(y-x\) is PSD. A projection means a self-adjoint idempotent.

For the fixed subgroup and character, set
\[
 T_A=\sum_{s\in G}A_ss^{-1},\qquad
 e=\frac d h\sum_{u\in H}\overline{\chi(u)}u,
 \qquad X_A=eT_Ae.
\]
Schur orthogonality gives \(e=e^*=e^2\) and \(\tau(e)=d^2/h\). Hermitian symmetry gives \(A_{s^{-1}}=\overline{A_s}\), so \(T_A=T_A^*\). Left multiplication by \(T_A\) is the Schur power matrix
\[
                    \pi(A)_{s,t}=A_{ts^{-1}}.
\]
If \(A_{ij}=\langle v_i,v_j\rangle\), then \(\pi(A)\) is the Gram matrix of \(V_s=v_{s(1)}\otimes\cdots\otimes v_{s(n)}\). Hence \(T_A\succeq0\) and \(X_A\succeq0\).

Extracting the identity coefficient in \(eT_AeT_B\) gives the useful compact form of \eqref{eq:1.1}:
\begin{equation}\label{eq:1.2}
 C_{H,\chi}(A,B)
  =\frac{\tau(eT_AeT_B)}{\tau(e)}
  =\frac{\tau(X_AX_B)}{\tau(e)}
  =\frac{\langle X_A,X_B\rangle}{\tau(e)}.
\end{equation}
Indeed the term indexed by \(u,v\in H\) and \(s,t\in G\) contributes precisely when \(us^{-1}vt^{-1}=1\), or \(t=us^{-1}v\), and its prefactor is \((d/h)^2/\tau(e)=1/h\). The second equality uses \(e^2=e\) and cyclicity of the trace. The trace of a product of two positive operators is real and nonnegative: \(\tau(X_AX_B)=\tau(X_A^{1/2}X_BX_A^{1/2})\ge0\). Cyclicity also proves symmetry in \(A,B\).

When only one input is present, we abbreviate \(T=T_A\) and \(C_{H,\chi}(A)=C_{H,\chi}(A,A)\). For \(I\subseteq[n]\), \(A[I]\) is the principal submatrix on \(I\); \(A[I,J]\) specifies its row and column sets. For a square matrix \(X\), \(X(i\mid j)\) means the matrix obtained by deleting row \(i\) and column \(j\). Empty determinants and permanents are one.

\subsection{The determinant lower bound}\label{sec:1.2}

We first establish Schur's operator lower bound \cite{ref13}, in the form stated by Bapat and Sunder \cite{ref1}, and use it to prove the determinant lower bound in Conjecture~\ref{conjecture:1}.

\begin{lemma}[Schur's lower bound]\label{lemma:1.1}
For every complex Hermitian PSD matrix \(A\),
\[
                  T_A\succeq(\det A)1,
       \qquad \pi(A)\succeq(\det A)I.
\]
\end{lemma}

\begin{proof}
First suppose \(A\) is positive definite. Gram--Schmidt applied to Gram vectors gives orthonormal vectors \(f_1,\ldots,f_n\) and coefficients \(r_{ji}\) with
\[
 v_i=\sum_{j\le i}r_{ji}f_j,\qquad
                  \prod_i|r_{ii}|^2=\det A.
\]
The tensors \(F_s=f_{s(1)}\otimes\cdots\otimes f_{s(n)}\), \(s\in S_n\), are orthonormal. The coefficient \(\langle F_t,V_s\rangle=\prod_k r_{t(k),s(k)}\) vanishes unless \(t(k)\le s(k)\) for every \(k\). Since the sums of the two permutations' entries agree, this forces \(t=s\). Projection onto the span of the \(F_s\) therefore sends \(V_s\) to \((\prod_i r_{ii})F_s\). For arbitrary complex coefficients \(c_s\),
\[
 \left\|\sum_s c_sV_s\right\|^2
       \ge (\det A)\sum_s|c_s|^2.
\]
This is the asserted inequality for the Gram matrix \(\pi(A)\). For singular \(A\), apply the result to \(A+\varepsilon I\) and let \(\varepsilon\downarrow0\). Faithfulness of the regular representation gives the group-algebra statement.
\end{proof}

\begin{proposition}[sharp determinant floor]\label{proposition:1.2}
For all the inputs in Conjecture~\ref{conjecture:1},
\[
                         C_{H,\chi}(A,B)\ge\det A\det B.
\]
Equality holds for every pair \(A,B\) when \(H=S_n\) and \(\chi\) is the sign character.
\end{proposition}

\begin{proof}
Lemma~\ref{lemma:1.1} gives
\[
 U_A=X_A-(\det A)e\succeq0,\qquad
 U_B=X_B-(\det B)e\succeq0,
 \qquad eU_A=U_Ae=U_A,
\]
and the analogous identities for \(U_B\). Thus \eqref{eq:1.2} yields
\[
 C_{H,\chi}(A,B)=\det A\,\det B+
 \frac{(\det A)\tau(U_B)+(\det B)\tau(U_A)+\tau(U_AU_B)}{\tau(e)}
 \ge\det A\,\det B.
\]
All three terms in the numerator are nonnegative. For the sign character of \(S_n\), \(T_Ae=(\det A)e\) and \(T_Be=(\det B)e\), so equality follows. This also shows that the universal lower bound is sharp.
\end{proof}

\subsection{The self-form and its equivalence to the mixed form}\label{sec:1.3}

Taking \(B=A\) in \eqref{eq:1.2} gives
\[
                  C_{H,\chi}(A)=\frac{\|eT_Ae\|_2^2}{\tau(e)}.
\]
The \emph{self-form} of the conjectured upper bound is therefore
\begin{equation}\label{eq:1.3}
                   \frac{\|eT_Ae\|_2^2}{\tau(e)}\le\operatorname{per}(A)^2.
\end{equation}
Its determinant companion, \((\det A)^2\le C_{H,\chi}(A)\), is already proved by Proposition~\ref{proposition:1.2}.

For any nonzero projection \(p\in\mathbb C[S_n]\), its normalized energy is \(\|pT_Ap\|_2^2/\tau(p)\). In particular, \(C_{H,\chi}(A)\) is the normalized energy of \(p=e\).

\begin{proposition}[equivalence]\label{proposition:1.3}
Fix \(n\), \(H\le S_n\), and \(\chi\). The mixed upper bound in Conjecture~\ref{conjecture:1} holds for every PSD pair \(A,B\) if and only if \eqref{eq:1.3} holds for every PSD matrix \(A\).
\end{proposition}

\begin{proof}
The forward implication follows by setting \(B=A\). Conversely, Cauchy--Schwarz in the coefficient inner product gives
\[
 0\le C_{H,\chi}(A,B)
 \le\frac{\|X_A\|_2\|X_B\|_2}{\tau(e)}
 =\sqrt{C_{H,\chi}(A)C_{H,\chi}(B)}\le \operatorname{per}(A)\operatorname{per}(B).
\]
The last step uses \eqref{eq:1.3} for both inputs and the nonnegativity of permanents of PSD matrices. This nonnegativity also follows directly from the constant vector of \(\pi(A)\), whose eigenvalue is \(\operatorname{per}(A)\).
\end{proof}

For fixed \((n,H,\chi)\), we say that the generalized quadratic inequality holds if both bounds in Conjecture~\ref{conjecture:1} hold for every PSD pair \(A,B\) of order \(n\). By Proposition~\ref{proposition:1.2} and Proposition~\ref{proposition:1.3}, this is equivalent to \eqref{eq:1.3} holding for every PSD matrix \(A\) of order \(n\).

We shall also use a vector form of \eqref{eq:1.3}. Extend \(\chi\) by zero outside \(H\), and define
\[
 z_s=\frac{\overline{\chi(s)}}{\sqrt h},\qquad
 E=\frac d h\sum_{u\in H}\overline{\chi(u)}\lambda_u,
 \qquad (\lambda_u f)(s)=f(u^{-1}s).
\]
Here \(E\) is left multiplication by \(e\), and \(z=e/\sqrt{\tau(e)}\) as a coefficient vector. Hence \(E\) is an orthogonal projection, \(Ez=z\), \(\|z\|=1\), and
\[
 C_{H,\chi}(A)=\|E\pi(A)z\|^2,
 \qquad C_{H,\chi}(A,B)=\langle E\pi(A)z,E\pi(B)z\rangle.
\]

\subsection{The main theorem}\label{sec:1.4}

\begin{theorem}\label{theorem:1}
For \(1\le n\le5\), every pair of complex Hermitian PSD matrices \(A,B\) of order \(n\), every embedded subgroup \(H\le S_n\), and every irreducible character \(\chi\) of \(H\),
\[
                  \det A\det B\le C_{H,\chi}(A,B)\le \operatorname{per}(A)\operatorname{per}(B).
\]
Equivalently, the self-form \eqref{eq:1.3} holds for all these subgroups and characters through order five.
\end{theorem}

The lower bound has been proved in every order, so it remains to prove the self-form of the upper bound. The stronger \emph{permanent-on-top inequality} is
\[
                  0\preceq\pi(A)\preceq \operatorname{per}(A) I.
\]
It implies \eqref{eq:1.3}, since \(E\) is an orthogonal projection and \(\|z\|=1\). Soules proposed this spectral conjecture in his unpublished 1966 thesis \cite[\S{}1]{ref15}. Bapat and Sunder proved it through order three \cite{ref1}. Shchesnovich disproved it in general \cite{ref14}, and Tran gave a simple order-five example \cite{ref17}. The order-four complex case is proved in \cite[Theorem~3.1]{ref5}; Liu \cite{ref7} proved the real case and the complex case of rank at most two.

Section~\ref{sec:2} states the three special cases and derives them explicitly. Section~\ref{sec:3} proves the self-form through order five, using the earlier order-four permanent-on-top theorem, the full-group order-five quadratic theorem, and eleven exact polynomial certificates. Appendix~\ref{sec:A} states the certificates, justifies their positivity, and describes their standalone exact replay.

\section{Special cases}\label{sec:2}

\subsection{Lieb's generalized permanental-dominance conjecture}\label{sec:2.1}

For a complex Hermitian PSD matrix \(A\), a subgroup \(H\le S_n\), and an irreducible character \(\chi\) of degree \(d\), define the normalized generalized matrix function
\[
             L_{H,\chi}(A)=\frac1d\sum_{u\in H}
                         \overline{\chi(u)}A_u.
\]
Lieb's permanental-dominance conjecture, here in its form for arbitrary embedded subgroups, asserts the upper bound in
\[
                         \det A\le L_{H,\chi}(A)\le\operatorname{per}A
\]
for every order, subgroup, and irreducible character \cite{ref6,ref18}. The determinant lower bound is Schur's inequality \cite{ref1,ref13}. Replacing \(\chi\) by its conjugate gives the convention in which the character values are not conjugated.

Lieb's permanental-dominance conjecture was proved for all subgroups through order three as a consequence of the permanent-on-top theorem \cite{ref1}; see also the order-three study \cite{ref16}. It was subsequently proved for all subgroups at order four \cite{ref20}, order five \cite{ref10,ref19}, and order six \cite{ref11}. For \(H=S_n\), the generalized matrix functions are immanants, indexed by partitions \(\lambda\vdash n\). A partition of \(n\) is a nonincreasing list of positive integers with sum \(n\), and its Durfee rank is \(\max\{i:\lambda_i\ge i\}\). In this full-group case Kunisky proves the inequality for \(n\ge10^{132}\), for \(n\le211\), and for every partition of Durfee rank at most 13 \cite{ref4}. The large-order bound is formalized in Lean; the \(n\le211\) and Durfee-rank-at-most-13 bounds also rely on exact certificates checked outside Lean. These full-group results do not settle arbitrary embedded subgroups.

\begin{proposition}\label{proposition:2.1}
For every complex Hermitian PSD matrix \(A\) of order \(n\), subgroup \(H\le S_n\), and irreducible character \(\chi\) of \(H\),
\[
                         C_{H,\chi}(A,I_n)=L_{H,\chi}(A).
\]
Consequently, Conjecture~\ref{conjecture:1} implies Lieb's permanental-dominance conjecture.
\end{proposition}

\begin{proof}
Since \(T_{I_n}=1\) and \(X_{I_n}=e\), \eqref{eq:1.2} gives
\[
 C_{H,\chi}(A,I_n)=\frac{\tau(eT_Ae)}{\tau(e)}
  =\frac{(d/h)\sum_{u\in H}\overline{\chi(u)}A_u}{d^2/h}
  =L_{H,\chi}(A).
\]
Now \(\det I_n=\operatorname{per}I_n=1\), so Conjecture~\ref{conjecture:1} gives \(\det A\le L_{H,\chi}(A)\le\operatorname{per}A\).
\end{proof}

\subsection{Chollet's inequality}\label{sec:2.2}

For matrices of the same order, their Hadamard product is \((A\circ B)_{ij}=A_{ij}B_{ij}\). Chollet's inequality states that, for every pair of complex Hermitian PSD matrices \(A,B\),
\[
                \operatorname{per}(A\circ B)
                   \le\operatorname{per}A\operatorname{per}B.
\]
Chollet proposed it in 1982 \cite{ref2}. The cases through order three follow from Bapat and Sunder's spectral theorem \cite{ref1}. Hutchinson proved the real order-four case \cite{ref3}, and Rodtes proved the complex order-four case \cite{ref12}. The inequality is now proved in every order: Liu gave a computer-assisted proof \cite{ref8}, and Zhang gave an independent analytic proof using Gaussian moments and an entropy inequality \cite{ref21}.

For a matrix \(B\), write \(\overline B\) for its entrywise complex conjugate.

\begin{proposition}\label{proposition:2.2}
For every pair of complex Hermitian PSD matrices \(A,B\) of order \(n\),
\[
                  C_{\{1\},1}(A,B)=\operatorname{per}(A\circ\overline B).
\]
Consequently, Conjecture~\ref{conjecture:1} implies Chollet's inequality.
\end{proposition}

\begin{proof}
With \(H=\{1\}\) and its trivial character, \eqref{eq:1.1} becomes
\[
 C_{\{1\},1}(A,B)=\sum_{s\in S_n}A_sB_{s^{-1}}
   =\sum_s A_s\overline{B_s}
   =\operatorname{per}(A\circ\overline B).
\]
Conjugation preserves positive semidefiniteness, the permanent, and the determinant. Replacing \(B\) by \(\overline B\) therefore gives Chollet's inequality, while Proposition~\ref{proposition:1.2} gives its determinant companion
\[
                  \det A\det B\le\operatorname{per}(A\circ B).
\]
Taking \(B=A\) in the identity gives the self-form \(\operatorname{per}(A\circ\overline A)\le(\operatorname{per}A)^2\), which is equivalent to the mixed upper bound by Proposition~\ref{proposition:1.3}.
\end{proof}

\subsection{The author's quadratic permanent conjecture}\label{sec:2.3}

Let \(\chi_\lambda\) be the irreducible character of \(S_n\) indexed by a partition \(\lambda\vdash n\), and write \(d_\lambda=\chi_\lambda(1)\). The author's quadratic permanent conjecture \cite{ref5} states that, for every complex Hermitian PSD matrix \(A\),
\[
 \frac1{d_\lambda}\sum_{s,t\in S_n}
              \chi_\lambda(st)A_sA_t
                       \le(\operatorname{per}A)^2.
\]
This conjecture was formulated in \cite[Conjecture~1.1]{ref5} and proved through order five in \cite[Theorem~4.1]{ref5}. The implications connecting it to permanent-on-top, immanant dominance, and Chollet's inequality are \cite[Theorem~2.1]{ref5}. The full-group conjecture remains open in arbitrary order. The present paper extends the formulation to every embedded subgroup and proves that extension through order five.

\begin{proposition}\label{proposition:2.3}
For every pair of complex Hermitian PSD matrices \(A,B\) of order \(n\) and every partition \(\lambda\vdash n\),
\[
 C_{S_n,\chi_\lambda}(A,B)
   =\frac1{d_\lambda}\sum_{s,t\in S_n}\chi_\lambda(st)A_sB_t.
\]
Consequently, Conjecture~\ref{conjecture:1} implies the author's quadratic permanent conjecture.
\end{proposition}

\begin{proof}
For \(H=S_n\) and \(\chi=\chi_\lambda\), the projection \(e\) is central, so \eqref{eq:1.2} gives \(C_{S_n,\chi_\lambda}(A,B)=\tau(eT_AT_B)/\tau(e)\). Extracting the identity coefficient gives the displayed sum: symmetric-group characters are real, and \(\chi_\lambda(ts)=\chi_\lambda(st)\) because \(ts\) and \(st\) are conjugate. Setting \(B=A\) recovers the author's conjecture. Proposition~\ref{proposition:1.2} and Proposition~\ref{proposition:1.3} give its equivalent mixed form with the determinant lower bound,
\[
 \det A\det B\le\frac1{d_\lambda}\sum_{s,t\in S_n}
             \chi_\lambda(st)A_sB_t\le\operatorname{per}(A)\operatorname{per}(B).
\]
\end{proof}

\section{Proof of Theorem~\ref*{theorem:1}}\label{sec:3}

\subsection{Preliminaries and proof organization}\label{sec:3.1}

For a unitary irreducible representation \(\rho_\lambda\) of \(G\), write \(F_\lambda=\rho_\lambda(T)\), \(Q_\lambda=\rho_\lambda(e)\) and \(d_\lambda=\dim\rho_\lambda\). With the Frobenius norm \(\|M\|_F^2=\operatorname{tr}(M^*M)\), Plancherel gives
\begin{equation}\label{eq:3.1}
 C_{H,\chi}=
 \frac{\sum_{\lambda\vdash n}d_\lambda\|Q_\lambda F_\lambda Q_\lambda\|_F^2}
      {\sum_{\lambda\vdash n}d_\lambda\operatorname{rank}Q_\lambda}.
\end{equation}
Here \(\lambda\vdash n\) indexes an irreducible representation of \(S_n\). The denominator equals \(n!\tau(e)\): this is Plancherel applied to the projection \(e\). Every Fourier block is PSD because \(T_A\succeq0\).

A zero diagonal entry forces its row and column to vanish and kills all monomials. Otherwise positive diagonal congruence scales \(T\) and \(\operatorname{per}(A)\) alike. We may therefore use a correlation matrix \(A'\), meaning a PSD matrix with all diagonal entries one. If \(D=\prod_i A_{ii}\), then \(A_s=D A'_s\), \(T_A=DT_{A'}\), and \(\operatorname{per}(A)=D\operatorname{per}(A')\). On positive diagonals \(\operatorname{per}(A)>0\) by the permanent diagonal-product lower bound \(\operatorname{per}(A)\ge\prod_i A_{ii}\) \cite{ref9}.

\begin{lemma}[relabeling]\label{lemma:3.1}
For \(g\in S_n\), define
\[
 A^g_{ij}=A_{g^{-1}(i),g^{-1}(j)},\qquad H^g=gHg^{-1},\qquad
 \chi^g(u)=\chi(g^{-1}ug)\quad(u\in H^g).
\]
Then \(A^g\succeq0\) whenever \(A\succeq0\), and
\[
 \operatorname{per}A^g=\operatorname{per}A,\qquad
 C_{H^g,\chi^g}(A^g)=C_{H,\chi}(A).
\]
\end{lemma}

\begin{proof}
Relabeling is permutation congruence. Direct substitution gives \((A^g)_s=A_{g^{-1}sg}\), and hence \(T_{A^g}=gT_Ag^{-1}\) and \(e_{H^g,\chi^g}=ge_{H,\chi}g^{-1}\). Conjugation preserves the coefficient norm and the identity coefficient, proving the assertion.
\end{proof}

After treating orders at most four, Lemma~\ref{lemma:3.2} divides the order-five subgroups into four action types. Sections~\ref{sec:3.3}--\ref{sec:3.6} follow those types in the same order. Table~\ref{table:1} lists the character families within each type and points to the argument that proves each one. The longer cases are organized around the estimates and restrictions shared by several characters.

The certificate identities used below are specified and justified in Appendix~\ref{sec:A}.1. A square count is the number of stored polynomial-square terms before relabeling and transpose averaging. Their coefficient checks are exact; sampling matrices is not used to establish Theorem~\ref{theorem:1}. Section~\ref{sec:3.7} assembles the cases.

\subsection{The small orders and the four subgroup actions}\label{sec:3.2}

By the order-four permanent-on-top theorem \cite[Theorem~3.1]{ref5}, \(0\preceq\pi(A)\preceq \operatorname{per}(A)I\) for \(n=4\). Since \(E\) is an orthogonal projection and \(\|z\|=1\), this bounds \(\|E\pi(A)z\|\) by \(\operatorname{per}(A)\). For \(n<4\), pad with \(A\oplus I_{4-n}\) and extend \(H\) by fixing the new labels. The padded monomials vanish outside the embedded \(S_n\), so the coefficient norms, traces, and permanent in the desired inequality are unchanged. This proves all cases \(n\le4\).

Write \(A_n\) for the alternating subgroup of even permutations, \(C_k\) for a cyclic group of order \(k\), and \(D_{10}\) for the dihedral group of order ten. The affine group \(\operatorname{AGL}(1,5)\) consists of the maps \(x\mapsto ax+b\) on \(\mathbb F_5\), with \(a\ne0\).

\begin{lemma}[action classification]\label{lemma:3.2}
At order five, the following four cases are disjoint and exhaustive: \(H\) fixes a label; \(H\) has orbits of sizes three and two; \(H\) is transitive with a normal Sylow five-subgroup; or \(H=A_5\) or \(S_5\). In the second case \(H\), after relabeling, is \(S_3\times S_2\), \(C_3\times S_2\), or \((S_3\times S_2)\cap A_5\). In the third case it is \(C_5\), \(D_{10}\), or \(\operatorname{AGL}(1,5)\).
\end{lemma}

\begin{proof}
An intransitive action without a fixed label has orbit sizes three and two. Its images on those orbits are \(C_3\) or \(S_3\), and \(S_2\). A subgroup surjecting onto both factors either contains the pair swap and is the product, or projects injectively to the first factor and is the graph of a surjection to \(S_2\). Only the sign map on \(S_3\) gives the latter.

A transitive \(H\) contains a five-cycle. Its number of Sylow five-subgroups is at most six and congruent to one modulo five. In the normal case \(H\) lies between \(N=C_5\) and its normalizer \(F=\operatorname{AGL}(1,5)\). The quotient \(F/N\) is cyclic of order four, giving \(N,D_{10},F\). In the other case \(H\) contains all six Sylow five-subgroups of \(S_5\), hence all five-cycles. They generate \(A_5\): the subgroup they generate is nontrivial and normal in the simple group \(A_5\). Thus \(H=A_5\) or \(S_5\). Lemma~\ref{lemma:3.1} transports each representative to the original labels.
\end{proof}

For the triple-and-pair action, put \(I=\{1,2,3\}\), \(Y=S_I\times S_{\{4,5\}}\), \(c=(123)\), \(t=(45)\), \(L=\langle c,t\rangle=C_3\times S_2\), and \(Y^+=Y\cap A_5\). The symbols \(+\) and \(-\) denote the trivial and sign characters of a symmetric factor, with the triple factor first; \(\operatorname{sgn}(g)\) is \(+1\) for an even permutation and \(-1\) for an odd one. The common sign on \(Y^+\) is \((g,h)\mapsto\operatorname{sgn}(g)=\operatorname{sgn}(h)\). For the affine action, let \(N=\langle(12345)\rangle\) and let \(F\) be its normalizer, isomorphic to \(\operatorname{AGL}(1,5)\); the groups \(N\le H\le F\) are \(N,D_{10},F\).

A labeled pair is an actual embedded subgroup and character \((H,\chi)\) before identifying pairs under simultaneous relabeling. A relabeling orbit means simultaneous relabeling of the subgroup and character as in Lemma~\ref{lemma:3.1}. Table~\ref{table:1} groups orbits that share a proof. Relabeling interchanges the two nonreal characters of \(L\) at each fixed pair sign, the four nontrivial characters of \(N\), the two degree-two characters of \(D_{10}\), and the two degree-three characters of \(A_5\), within their respective families. The four action types account for \(31,13,10,11\) orbits and \(371,150,84,12\) labeled pairs, respectively, giving totals of 65 and 617. These counts can be checked from the subgroup data in the supplement; completeness follows from Lemma~\ref{lemma:3.2}.

\begingroup\small\setlength{\tabcolsep}{4pt}
\setlength{\tablewidth}{\dimexpr\linewidth-6\tabcolsep\relax}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.18\tablewidth}>{\raggedright\arraybackslash}p{0.28\tablewidth}>{\raggedright\arraybackslash}p{0.08\tablewidth}>{\raggedright\arraybackslash}p{0.46\tablewidth}@{}}
\caption{Order-five subgroup and character cases, up to simultaneous relabeling.}\label{table:1} \\
\toprule
\(H\) & Character family & Orbits & Proof location \\
\midrule
\endfirsthead
\toprule
\(H\) & Character family & Orbits & Proof location \\
\midrule
\endhead
Fixes a label & Every irreducible character & 31 & Section~\ref{sec:3.3}, Proposition~\ref{proposition:3.3} \\
\midrule
\(Y\) & \((+,+)\) & 1 & Section~\ref{sec:3.4.1}: double-coset sum \\
\(Y\) & \((+,-)\) & 1 & Section~\ref{sec:3.4.1}, Lemma~\ref{lemma:3.4} \\
\(Y\) & \((-,+)\) and \((-,-)\) & 2 & Section~\ref{sec:3.4.2}: two certificates \\
\(Y\) & Both degree-two characters & 2 & Section~\ref{sec:3.4.4}, Lemma~\ref{lemma:3.5} \\
\addlinespace[3pt]
\(L\) & Both real characters & 2 & Section~\ref{sec:3.4.3}: restriction from \(Y\) \\
\(L\) & Nonreal characters, either pair sign & 2 & Section~\ref{sec:3.4.4}, Lemma~\ref{lemma:3.5} \\
\addlinespace[3pt]
\(Y^+\) & Trivial character & 1 & Section~\ref{sec:3.4.3}: restriction from \(Y\) \\
\(Y^+\) & Common sign & 1 & Section~\ref{sec:3.4.3}: a certificate \\
\(Y^+\) & Degree-two character & 1 & Section~\ref{sec:3.4.3}: Proposition~\ref{proposition:3.3} \\
\midrule
\(N\le H\le F\) & Characters trivial on \(N\) & 7 & Section~\ref{sec:3.5.1}, Proposition~\ref{proposition:3.7}; deduction in Proposition~\ref{proposition:3.9} \\
\(N\le H\le F\) & Characters nontrivial on \(N\) & 3 & Section~\ref{sec:3.5.2}, Proposition~\ref{proposition:3.8}; deduction in Proposition~\ref{proposition:3.9} \\
\midrule
\(S_5\) & Every irreducible character & 7 & Section~\ref{sec:3.6.1}, by \cite[Theorem~4.1]{ref5} \\
\addlinespace[3pt]
\(A_5\) & Characters of degrees 1, 4 and 5 & 3 & Section~\ref{sec:3.6.2}, Proposition~\ref{proposition:3.10}: restriction from \(S_5\) \\
\(A_5\) & The two degree-three characters & 1 & Section~\ref{sec:3.6.2}, Proposition~\ref{proposition:3.10}: interpolation \\
\midrule
\textbf{Total} &  & \textbf{65} &  \\
\bottomrule\end{longtable}\endgroup

\subsection{Subgroups fixing a label}\label{sec:3.3}

One operator bound treats every character of every subgroup fixing a label. We prove it on the whole point-stabilizer space, then apply projection contraction.

\begin{proposition}[point-stabilizer column bound]\label{proposition:3.3}
For every complex Hermitian PSD matrix \(A\) of order five, identify \(\ell^2(S_4)\) with the vectors supported on the subgroup \(K=S_4\) fixing the fifth label. Then
\begin{equation}\label{eq:3.2}
              \|\pi(A)\xi\|\le \operatorname{per}(A)\|\xi\|\qquad(\xi\in\ell^2(S_4)).
\end{equation}
Consequently the generalized quadratic inequality holds for every subgroup fixing a label and every irreducible character of that subgroup.
\end{proposition}

\begin{proof}[\normalfont\bfseries Proof of Proposition~\ref*{proposition:3.3}]
To see the consequence, take the character vector \(z\) from Section~\ref{sec:1.3}. If \(H\) fixes the fifth label, then \(\operatorname{supp}z\subseteq H\subseteq K\). Projection contraction and \eqref{eq:3.2} give
\[
 C_{H,\chi}(A)=\|E\pi(A)z\|^2\le\|\pi(A)z\|^2\le \operatorname{per}(A)^2.
\]
Lemma~\ref{lemma:3.1} handles any other fixed label. Let \(J:\ell^2(K)\to\ell^2(G)\) be extension by zero. The proof of \eqref{eq:3.2} groups the rows of the operator \(\pi(A)J\) by the position of the last label, then compares the resulting operator column with one order-four Schur power.

Write \(n=m+1\), initially allowing general \(m\). The case \(A_{nn}=0\) is covered by the zero-diagonal observation in Section~\ref{sec:3.1}. Otherwise diagonal normalization allows \(A_{nn}=1\). Write \(A\) as the Gram matrix of \(v_1,\ldots,v_m,w\); then \(\|w\|=1\). Call the first \(m\) vectors the core. Write \(v_i=v_i^\perp+\alpha_i w\), let \(C\) be the Gram matrix of their perpendicular components, and take
\[
 B(t)_{ij}= C_{ij}+t\bar\alpha_i\alpha_j,\qquad
 X(t)_{g,h}=\prod_{j=1}^m B(t)_{g(j),h(j)}\quad (g,h\in K).
\]
For \(t\ge0\), \(X(t)\) is the Schur power matrix of \(B(t)\). Its expansion \(X(t)=\sum_{k=0}^m t^kX_k\) has PSD coefficients: \(X_k\) is a sum of Gram matrices of tensors with exactly \(k\) factors parallel to \(w\), and all remaining factors perpendicular to \(w\).

For each slot \(i\le m\) put
\[
 W_i(t)_{g,h}=\bar\alpha_{g(i)}\alpha_{h(i)}
                 \prod_{j\ne i}B(t)_{g(j),h(j)}
             =\sum_{k=1}^m t^{k-1}(W_{i,k})_{g,h}.
\]
Their coefficients \(W_{i,k}\) are PSD Gram sums with slot \(i\) and \(k-1\) further slots parallel to \(w\). Differentiating the product gives \(\sum_i W_{i,k}=kX_k\). If \(b_s=\bar A_s\), then \(W_i(1)_{g,h}=b_{g\cdot(i\,n)h^{-1}}\).

It follows that
\begin{equation}\label{eq:3.3}
 J^*\pi(A)^2J=X(1)^2+\sum_{i=1}^m W_i(1)^2.
\end{equation}
The \(K\) rows of \(\pi(A)J\) give \(X(1)\). Every permutation \(s\) that does not fix \(n\) has the form \(g\cdot(i\,n)\) for a unique \(i=s^{-1}(n)\) and \(g\in K\). Its entry in column \(h\) is \(b_{g\cdot(i\,n)h^{-1}}\). Stacking the resulting \(m+1\) Hermitian matrices proves \eqref{eq:3.3}.

Take \(y\ge1\) with \(y^{2k}\ge1+k^2\) for \(1\le k\le m\). Consider positive operators \(M_0=X_0\) and \(M_{i,k}=y^kW_{i,k}/k\). Their sum is \(X(y)\). In the standard basis \(\mathbf e_0,\ldots,\mathbf e_m\) of \(\mathbb C^{m+1}\), put
\[
 u_0=\mathbf e_0,\qquad u_{i,k}=y^{-k}(\mathbf e_0+k\mathbf e_i).
\]
Their squared norms are \(1\) and \(y^{-2k}(1+k^2)\le1\). The operator column with entries \(X(1),W_1(1),\ldots,W_m(1)\) is \(\sum_a u_a\otimes M_a\), where \(a\) runs over these indices. Its operator norm (the largest singular value) is at most \(\|\sum_a M_a\|_{\rm op}\). Indeed it factors as \((I\otimes V^*)\,\operatorname{diag}_a(u_a\otimes I)\,V\), where \(Vx=(M_a^{1/2}x)_a\), after identifying the finite direct sums. Consequently \(\|\pi(A)J\|_{\rm op}\le\|X(y)\|_{\rm op}\).

For \(m=4\), take \(y=5^{1/4}\). The four inequalities reduce to \(\sqrt5\ge2,\ 5\ge5,\ 5\sqrt5\ge10,\ 25\ge17\). The order-four permanent-on-top theorem \cite[Theorem~3.1]{ref5}, applied to \(B(y)\succeq0\), gives \(\|X(y)\|_{\rm op}\le\operatorname{per}B(y)\).

Write \(\operatorname{per}B(t)=\sum_{k=0}^m b_kt^k\). Every row of \(X(t)\) sums to \(\operatorname{per}B(t)\). For the all-ones vector \(\mathbf1\in\mathbb C^{m!}\), therefore,
\[
 \operatorname{per}B(t)=\frac{\langle\mathbf1,X(t)\mathbf1\rangle}{m!},\qquad
 b_k=\frac{\langle\mathbf1,X_k\mathbf1\rangle}{m!}\ge0.
\]
Permutations fixing \(n\) contribute \(\operatorname{per}B(1)\) to \(\operatorname{per}(A)\). Every other permutation is obtained uniquely by inserting \(n\) into an edge \(i\mapsto\sigma(i)\) of \(\sigma\in S_m\):
\[
 s(i)=n,\qquad s(n)=\sigma(i),\qquad s(j)=\sigma(j)\quad(j\ne i,n).
\]
This replaces the factor \(B(1)_{i,\sigma(i)}\) by \(A_{in}A_{n,\sigma(i)}=\overline{\alpha_i}\alpha_{\sigma(i)}\), precisely the replacement from differentiating that factor in \(\operatorname{per}B(t)\). Summing gives \(\operatorname{per}(A)=\operatorname{per}B(1)+\left.\frac{d}{dt}\operatorname{per}B(t)\right|_{t=1}\). Convexity in \(k\) gives \(y^k\le1+k(y^4-1)/4=1+k\) for \(0\le k\le4\). Hence \(\operatorname{per}B(y)\le\sum_k(1+k)b_k=\operatorname{per}(A)\), proving \eqref{eq:3.2}. Rescaling restores any positive last diagonal.
\end{proof}

\paragraph*{Remark.} For other core sizes the same factorization gives \(\|\pi(A)J\|_{\rm op}\le\|\pi(B(y))\|_{\rm op}\) whenever \(y^{2k}\ge1+k^2\) for \(1\le k\le m\), under the unit-last-diagonal normalization. The final comparison with \(\operatorname{per}(A)\) above uses \(m=4\).

\subsection{Orbits of sizes three and two}\label{sec:3.4}

We use \(Y,L,Y^+,c,t\) from Section~\ref{sec:3.2}. Section~\ref{sec:3.4.1} and Section~\ref{sec:3.4.2} prove the four one-dimensional characters of \(Y\). Section~\ref{sec:3.4.3} transfers these bounds to both real characters of \(L\) and treats all three characters of \(Y^+\). A common estimate in Section~\ref{sec:3.4.4} then proves both degree-two characters of \(Y\) and all nonreal characters of \(L\).

Put \(m_j=\sum_{s:\,|s(I)\setminus I|=j}A_s\) and \(b=\operatorname{per}A[I]\;|A_{45}|^2\). Then \(\operatorname{per}(A)=m_0+m_1+m_2\), \(b\ge0\), and \(m_j\ge0\). To justify the latter assertion, write \(A=\left(\begin{smallmatrix}X&Z\\Z^*&Y_0\end{smallmatrix}\right)\) in triple-and-pair order.

By Lieb's coefficient-positivity theorem \cite[\S{}II]{ref6}, the polynomial
\[
 \operatorname{per}
 \begin{pmatrix}
 tX&Z\\ Z^*&Y_0
 \end{pmatrix}
 =t^3m_0+t^2m_1+tm_2
\]
has nonnegative coefficients, so \(m_j\ge0\). If \(A\) has a zero row, all three coefficients vanish. For completeness, the following Gram-matrix argument proves the same assertion directly. The \(j\)-cross sum is
\[
 \sum_{I_1,I_2,J_1,J_2}
 \operatorname{per} Z[I_1,J_2]\,\overline{\operatorname{per} Z[I_2,J_1]}
 \operatorname{per} X[I_1^c,I_2^c]\operatorname{per} Y_0[J_1^c,J_2^c].
\]
The sum ranges over all four index sets of size \(j\) in their own block; complements are taken within that block. The matrices of complementary permanents are Gram matrices of symmetric tensor products. The sum is a positive quadratic form in the cross-block permanents, with one of these Gram matrices transposed.

\subsubsection{\texorpdfstring{Direct bounds for two characters of \(Y\)}{Direct bounds for two characters of Y}}\label{sec:3.4.1}

We first treat \((+,+)\) and \((+,-)\). A double coset of a subgroup \(J\) is a set \(JsJ=\{usv:u,v\in J\}\). For \(Y\), the double cosets are indexed by \(j=0,1,2\), with sizes \(12,72,36\). The trivial character \((+,+)\) averages each double coset, so
\[
 C_{Y,(+,+)}=m_0^2+m_1^2/6+m_2^2/3\le \operatorname{per}(A)^2.
\]
The mixed character \((+,-)\), trivial on the triple and sign on the pair, also admits a direct proof.

\begin{lemma}[signed-pair bound]\label{lemma:3.4}
For every complex Hermitian PSD matrix \(A\) of order five, \(C_{Y,(+,-)}(A)\le \operatorname{per}(A)^2\).
\end{lemma}

We compute the \((+,-)\) energy by compatible double cosets, then bound its signed cofactor term using positivity of the permanental adjugate.

\begin{proof}
By Section~\ref{sec:3.1} and continuity, it suffices to consider positive definite correlation matrices. Temporarily order the signed pair first, writing
\[
 A=\begin{pmatrix}U&Z\\Z^*&V\end{pmatrix},
 \qquad U\in\mathbb C^{2\times2},\quad V\in\mathbb C^{3\times3}.
\]
For a square matrix \(X\), let its permanental adjugate \(M_X\) have \(ji\) entry \(\operatorname{per}X(i\mid j)\). Let \(J_U\) be the determinant adjugate. Put
\[
 a=\det U\,\operatorname{per}V,\qquad
 \mu=\operatorname{tr}(Z^*J_UZM_V).
\]
For \(\mathcal D=YgY\), call the double coset compatible if \(\chi(h)=\chi(g^{-1}hg)\) for every \(h\in Y\cap gYg^{-1}\), where \(\chi=(+,-)\). Then \(\eta(hgk)=\chi(h)\chi(k)\) is well defined for \(h,k\in Y\), and put \(S_{\mathcal D}=\sum_{s\in\mathcal D}\eta(s)A_s\). The component of \(eTe\) supported on \(\mathcal D\) has coefficients of modulus \(|S_{\mathcal D}|/|\mathcal D|\). Thus its contribution to \(\|eTe\|_2^2/\tau(e)\) is \(12|S_{\mathcal D}|^2/|\mathcal D|\). If compatibility fails, the two character actions disagree and force that component to vanish.

The \(j=0\) double coset is internal to \(Y\), has signed sum \(a\), and has size 12. Exchanging one label in each direction gives the \(j=1\) double coset of size 72. In the pair-first ordering, choose \(g=(1\,3)\). If pair row \(i\) maps to triple column \(k\), and triple row \(\ell\) maps to pair column \(j\), with indices taken within their blocks, the weight of \(s=hgr\) is \(\chi(h)\chi(r)=(-1)^{i+j}\). Summing the remaining entries therefore gives
\[
 S_{YgY}
 =\sum_{i,j=1}^{2}\sum_{k,\ell=1}^{3}
 \overline{Z_{j\ell}}\,(J_U)_{ji}\,Z_{ik}\,(M_V)_{k\ell}
 =\operatorname{tr}(Z^*J_UZM_V)=\mu.
\]
For \(j=2\), the transposition of the exchanged pair is conjugated into the triple, where the character is trivial. The character actions disagree, so this double coset projects to zero. Consequently
\[
 C_{Y,(+,-)}=a^2+\mu^2/6.
\]
The same cofactor expansion without signs gives
\[
 m_1=\operatorname{tr}(Z^*M_UZM_V).
\]
The matrix \(M_V\) is PSD: it is the transpose of the Gram matrix of the symmetric tensor products obtained by deleting one of the three Gram vectors, with a common positive normalization. Also \(J_U=\det(U)U^{-1}\succeq0\). The Schur complement and cofactor expansion of the permanent yield
\[
 0\le\mu\le\det(U)\operatorname{tr}(VM_V)
       =3\det(U)\operatorname{per}V=3a.
\]
Write \(r=|U_{12}|<1\), \(\kappa=(1-r)/(1+r)>0\), and \(\nu=\mu/a\). Since \(U=M_U\) has eigenvalues \(1\pm r\), one has \(M_U\succeq\kappa J_U\) and \(m_0/a=(\kappa+\kappa^{-1})/2\). In particular,
\[
 m_1-\kappa\mu
 =\operatorname{tr}\big((M_U-\kappa J_U)ZM_VZ^*\big)\ge0.
\]
Together with \(m_2\ge0\), this gives \(\operatorname{per}(A)\ge m_0+\kappa\mu\). Therefore
\[
 \operatorname{per}(A)/a\ \ge\ (\kappa+\kappa^{-1})/2+\kappa\nu
       \ \ge\ \sqrt{1+2\nu}\ \ge\ \sqrt{1+\nu^2/6}.
\]
The middle inequality is AM--GM, and the last uses \(0\le\nu\le3\). Thus \(\operatorname{per}(A)^2\ge a^2+\mu^2/6\), proving the lemma. Continuity and diagonal rescaling cover every PSD input.
\end{proof}

\subsubsection{\texorpdfstring{The other two one-dimensional characters of \(Y\)}{The other two one-dimensional characters of Y}}\label{sec:3.4.2}

The characters \((-,+)\) and \((-,-)\) use exact certificates. For a real irreducible character \(\chi\) of \(H\), extended by zero outside \(H\), define
\[
 K_\chi(s,t)=\sum_{g\in H}\chi(g)\chi(sg^{-1}t).
\]
Extracting the identity coefficient in \(eTeT\) gives
\[
 |H|C_{H,\chi}=\sum_{s,t}A_s A_tK_\chi(s,t).
\]
Appendix~\ref{sec:A} supplies positive rational principal-minor square representations of \(12(\operatorname{per}(A)^2-C_{Y,(-,-)})\) with 410 squares and of \(12(\operatorname{per}(A)^2-C_{Y,(-,+)}-2bm_1)\) with 406 squares. Since \(2bm_1\ge0\), both characters satisfy the desired inequality.

These two certificates complete the four one-dimensional characters of \(Y\).

\subsubsection{\texorpdfstring{Restriction to \(L\) and the characters of \(Y^+\)}{Restriction to L and the characters of Y\textasciicircum{}+}}\label{sec:3.4.3}

We next obtain both real characters of \(L\) and the trivial character of \(Y^+\) from the characters just proved. The sets of \(S_5\) representations induced from \((+,+),(+,-),(-,+),(-,-)\) have partition labels, respectively,
\[
 \{5,41,32\},\quad \{41,311\},\quad
 \{2111,311\},\quad \{11111,2111,221\}.
\]
This follows from the horizontal- and vertical-strip forms of Pieri's rule. Here, for example, \(311\) abbreviates the partition \((3,1,1)\).

Let \(H'\) be either index-two subgroup \(L\) or \(Y^+\) of \(Y\). If a real character \(\psi\) of \(H'\) has two extensions \(\psi_1,\psi_2\) to \(Y\), then \(e_{H',\psi}=e_{Y,\psi_1}+e_{Y,\psi_2}\). Write these two extension projectors as \(e_1,e_2\). The Fourier support of a projection is the set of irreducible \(S_5\) summands on which it is nonzero. If the two extension projectors have disjoint Fourier supports, both mixed corners \(e_1Te_2\) and \(e_2Te_1\) vanish. Their equal traces then make the restricted character's normalized energy the mean of the two extension energies. The displayed supports establish this for both real characters of \(L\), whose extensions have opposite triple signs at fixed pair sign, and for the trivial character of \(Y^+\), whose extensions are \((+,+)\) and \((-,-)\).

The common block sign on \(Y^+\) is \(\chi(g,h)=\operatorname{sgn}(g)=\operatorname{sgn}(h)\) for \((g,h)\in Y^+\). Appendix~\ref{sec:A} gives a 410-square certificate for \(6(\operatorname{per}(A)^2-C_{Y^+,\chi})\). The remaining irreducible character of \(Y^+\cong S_3\) is its degree-two standard character. Its projector is \((2-c-c^2)/3\), supported on a point stabilizer, so Proposition~\ref{proposition:3.3} applies.

This completes all characters of \(Y^+\) and both real characters of \(L\).

\subsubsection{\texorpdfstring{A common bound for the remaining characters of \(Y\) and \(L\)}{A common bound for the remaining characters of Y and L}}\label{sec:3.4.4}

Only the degree-two characters of \(Y\) and the nonreal characters of \(L\) remain. They will be bounded together. For each pair character \(\epsilon=\pm1\), put
\[
 q=(2-c-c^2)(1+\epsilon t)/6=e_++e_- .
\]
Here \(e_\pm\) are the character projections for the two nonreal characters \(\chi_\pm\) of \(L\) with pair sign \(\epsilon\), and \(q\) is the projection for the standard triple representation of \(Y\) with that pair sign. Their traces are \(1/6,1/6,1/3\).

\begin{lemma}[common projection bound]\label{lemma:3.5}
For every complex Hermitian PSD matrix \(A\) of order five and each \(p\in\{q,e_+,e_-\}\),
\[
 \frac{\|pTp\|_2^2}{\tau(p)}\le \operatorname{per}(A)^2.
\]
\end{lemma}

The proof bounds the three normalized energies by one polynomial expression, including the off-diagonal corners between \(e_+\) and \(e_-\).

\begin{proof}
Let \(O=Y\setminus L,\ U=S_5\setminus Y\), and write \(T_S=\sum_{s\in S}A_s s^{-1}\) for any subset \(S\). The three pieces \(L,O,U\) are closed under left and right \(L\)-multiplication and inversion, so their projected outputs have disjoint supports. Elements of \(O\) interchange the two nonreal \(C_3\) characters, giving \(e_\pm T_Oe_\pm=0\). Since \(L\) is abelian,
\[
 e_+T_Le_-=e_-T_Le_+=0,\qquad
 qT_Lq=\lambda_+e_++\lambda_-e_-,
 \quad \lambda_\sigma=\sum_{s\in L}\overline{\chi_\sigma(s)}A_s.
\]
The traces give
\[
 \frac{\|qT_Lq\|_2^2}{\tau(q)}
       =\frac{|\lambda_+|^2+|\lambda_-|^2}{2}.
\]

For positive diagonals, use the correlation normalization \(A'\) and factor \(D\) of Section~\ref{sec:3.1}. Let \(x_1=|A'_{12}|^2\), \(x_2=|A'_{23}|^2\), \(x_3=|A'_{31}|^2\), \(\beta=|A'_{45}|^2\), and \(\zeta=A'_{12}A'_{23}A'_{31}\). The scalars \(\lambda_\pm\) are \(D(1+\epsilon\beta)(1+2\Re(\omega^{\pm1}\zeta))\), in either order, where \(\omega^3=1,\ \omega\ne1\). Each squared modulus, and therefore their mean, is bounded by
\[
 B_\epsilon=D^2(1+\epsilon\beta)^2
 \left[1+\tfrac23\left(\sum_i x_i+\sum_{i<j}x_ix_j\right)+4x_1x_2x_3\right].
\]
Indeed \(|\zeta|^2=x_1x_2x_3\) and \(2|\zeta|\le x_i+x_jx_k\) for each distinct triple of indices. Thus each of \(p=q,e_+,e_-\) has normalized energy bounded by
\[
 \frac{\|pTp\|_2^2}{\tau(p)}\le B_\epsilon+3\|qT_Oq\|_2^2+6\|qT_Uq\|_2^2.
\]
Indeed the normalized \(q\)-energy uses \(1/\tau(q)=3\) on each region. Its \(L\)-term is the mean just bounded by \(B_\epsilon\); its \(O\)-term is the one displayed. For \(q\), the exact factor on \(U\) is three, which may be increased to six because that squared norm is nonnegative. Each \(e_\sigma\) has reciprocal trace six, no \(O\)-term, and an \(L\)-term bounded by \(B_\epsilon\). Since \(e_\sigma q=qe_\sigma=e_\sigma\), orthogonal compression gives
\[
 \|e_\sigma T_Ue_\sigma\|_2
 =\|e_\sigma(qT_Uq)e_\sigma\|_2\le\|qT_Uq\|_2.
\]
The four corners are orthogonal for the coefficient inner product:
\[
 \|qT_Uq\|_2^2
 =\sum_{\sigma,\eta\in\{+,-\}}\|e_\sigma T_Ue_\eta\|_2^2.
\]
Thus the common bound includes both off-diagonal terms, as well as the two diagonal ones.

For \(\epsilon=+1,-1\) the following exact polynomials have respectively 406 and 410 positive principal-minor squares after averaging over \(Y\) and transpose:
\begin{equation}\label{eq:3.4}
 12\left[\operatorname{per}(A)^2-B_\epsilon-3\|qT_Oq\|_2^2-6\|qT_Uq\|_2^2
      -2\mathbf1_{\epsilon=+1}b\,m_1\right].
\end{equation}
The additional term \(2bm_1\) is nonnegative. The identities therefore bound all three normalized energies by \(\operatorname{per}(A)^2\). Zero diagonals are covered by Section~\ref{sec:3.1}, completing the proof of the lemma.
\end{proof}

\subsubsection{Completion of the triple-and-pair case}\label{sec:3.4.5}

\begin{proposition}[triple-and-pair actions]\label{proposition:3.6}
The generalized quadratic inequality holds for every complex Hermitian PSD matrix of order five and every irreducible character of \(Y,L,Y^+\), including every simultaneous relabeling.
\end{proposition}

\begin{proof}
The direct \((+,+)\) calculation, Lemma~\ref{lemma:3.4}, and the two linear certificates treat all four one-dimensional characters of \(Y\). The index-two argument treats both real characters of \(L\) and the trivial character of \(Y^+\). The common-sign certificate and Proposition~\ref{proposition:3.3} treat the other two characters of \(Y^+\). Lemma~\ref{lemma:3.5} treats both degree-two characters of \(Y\) and both conjugate pairs of nonreal characters of \(L\). Thus all four one-dimensional and both degree-two characters of \(Y\), both real characters and both conjugate pairs of nonreal characters of \(L\), and the trivial, common-sign, and standard characters of \(Y^+\) are covered. These comprise \(6+4+3=13\) relabeling orbits. Lemma~\ref{lemma:3.1} transports the result to each fixed embedding.
\end{proof}

\subsection{Transitive affine subgroups}\label{sec:3.5}

Identify the five matrix labels with \(\mathbb F_5\), so that \(N\) acts by translations and \(F=N\rtimes\mathbb F_5^\times\). The proof splits according to whether the character is trivial on \(N\). Section~\ref{sec:3.5.1} gives a bound on the \(N\)-fixed space for the first class. Section~\ref{sec:3.5.2} gives a different bound for the second class, whose projections belong to \(\mathbb C[N]\). Section~\ref{sec:3.5.3} applies these bounds to all three groups \(N,D_{10},F\).

\subsubsection{Characters trivial on the five-cycle subgroup}\label{sec:3.5.1}

Put \(p_0=\frac15\sum_{g\in N}g\). The following estimate bounds the compression to the \(N\)-fixed space.

\begin{proposition}[five-cycle fixed-space bound]\label{proposition:3.7}
For every complex Hermitian PSD matrix \(A\) of order five,
\begin{equation}\label{eq:3.5}
                        0\preceq p_0 T p_0\preceq \operatorname{per}(A)p_0 .
\end{equation}
The same assertion holds for each conjugate copy of \(N\).
\end{proposition}

Here the order is the operator order in the regular representation. The range of \(p_0\) is the \(N\)-fixed subspace and has dimension \([S_5:N]=120/5=24\). We prove the bound on each irreducible summand; only two scalar compressions and one two-dimensional compression need certificates.

\begin{proof}
The multiplicities of the trivial \(N\)-character in the seven irreducible representations of \(S_5\) are obtained by averaging the identity character value and those on the four five-cycles:
\[
\begin{array}{c|rrrrrrr}
\lambda&11111&2111&221&311&32&41&5\\ \hline
\operatorname{rank}\rho_\lambda(p_0)&1&0&1&2&1&0&1.
\end{array}
\]
The scalar blocks give \(\Delta=\det A\) and \(\operatorname{per}(A)\), with \(0\le\Delta\le D\le \operatorname{per}(A)\). In the one-dimensional corners put \(m=\sum_{s\in F}A_s,\ a=\sum_{s\in F}\operatorname{sgn}(s)A_s\). Here \(\operatorname{sgn}(s)\) is the sign of the permutation. The two compressed eigenvalues are
\begin{equation}\label{eq:3.6}
                     f_{221}=(6m-\operatorname{per}(A))/5,\qquad f_{32}=(6a-\Delta)/5.
\end{equation}
To derive \eqref{eq:3.6}, let \(\Omega\) be the six Sylow five-subgroups, with coordinate vector \(\delta_N\) and all-ones vector \(\mathbf1\). The given \(N\) acts freely on the other five points, because a Sylow normalizer has a unique subgroup of order five. Thus its two orbits are \(\{N\}\) and the other five points, and its fixed subspace is \(\operatorname{span}\{\delta_N,\mathbf1\}\). The six-point action of \(S_5\) is doubly transitive, so the complement to the constants is irreducible. It has degree five and transposition trace \(-1\), hence is \(221\).

The \(N\)-fixed line in this summand is spanned by
\[
 v=\delta_N-\tfrac16\mathbf1,\qquad \|v\|^2=\tfrac56.
\]
The stabilizer of \(N\) is \(F\), so
\[
 \langle\delta_N,\rho(T)\delta_N\rangle=\sum_{s\in F}A_s=m.
\]
The constant component has squared norm \(1/6\); the orthogonal irreducible components give
\[
 m=\tfrac16\operatorname{per}(A)+\tfrac56f_{221}.
\]
Twisting the representation by sign preserves its \(N\)-fixed vectors, replaces the constant summand by sign, and replaces \(221\) by \(32\). The same calculation gives
\[
 a=\tfrac16\Delta+\tfrac56f_{32},
\]
which proves \eqref{eq:3.6}. These scalars are eigenvalues of the compressions to the fixed lines; the lines need not be invariant under \(T\).

For \(\lambda=311\), in the second exterior power \(\bigwedge^2\mathbb C^5\) with orthonormal basis \(e_i\wedge e_j\), \(i<j\), let \(w_d=\sum_i e_i\wedge e_{i+d}\) for \(d=1,2\). They are orthogonal of squared norm five. The exterior square of the permutation representation is \(41\oplus311\) and \(41\) has no fixed vector. In the normalized basis \(w_d/\sqrt5\) the remaining Hermitian corner is
\[
                   R_{de}=\tfrac15\sum_s A_s\langle w_d,\rho(s^{-1})w_e\rangle .
\]
Four exact polynomial identities give its bound and both one-dimensional bounds. Each row of Table~\ref{table:2} is a positive rational principal-minor square sum averaged over \(F\) and transpose.

\begingroup\small\setlength{\tabcolsep}{4pt}
\setlength{\tablewidth}{\dimexpr\linewidth-2\tabcolsep\relax}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.75\tablewidth}>{\raggedright\arraybackslash}p{0.25\tablewidth}@{}}
\caption{Certificate targets for the five-cycle fixed-space bound.}\label{table:2} \\
\toprule
Polynomial & Number of squares \\
\midrule\endfirsthead
\toprule
Polynomial & Number of squares \\
\midrule\endhead
\(5\operatorname{per}(A)(\operatorname{per}(A)-f_{32})=\operatorname{per}(A)(5\operatorname{per}(A)+\Delta-6a)\) & 223 \\
\(5\operatorname{per}(A)(\operatorname{per}(A)-f_{221})=6\operatorname{per}(A)(\operatorname{per}(A)-m)\) & 223 \\
\(5\operatorname{per}(A)(2\operatorname{per}(A)-\operatorname{tr}R)\) & 223 \\
\(50\det(\operatorname{per}(A) I_2-R)\) & 220 \\
\bottomrule\end{longtable}\endgroup

On positive diagonals \(\operatorname{per}(A)>0\), so the first two identities bound the one-dimensional compressions. The last two give nonnegative trace and determinant of \(\operatorname{per}(A)I_2-R\), hence positive semidefiniteness. Zero diagonals were handled in Section~\ref{sec:3.1}. This proves \eqref{eq:3.5}, and Lemma~\ref{lemma:3.1} proves it for every conjugate copy of \(N\).
\end{proof}

\subsubsection{Characters nontrivial on the five-cycle subgroup}\label{sec:3.5.2}

For characters nontrivial on \(N\), we need a different estimate. It in fact holds for every nonzero projection in \(\mathbb C[N]\).

We split \(Te\) according to the image of one label, bound the resulting cofactor sum, and apply the 81-square certificate.

\begin{proposition}[translation-projection bound]\label{proposition:3.8}
Let \(A\) be a complex Hermitian PSD matrix of order five with positive diagonal entries, let \(A'\) be its correlation normalization, and put \(D=\prod_i A_{ii}\). Every nonzero projection \(e\in\mathbb C[N]\) satisfies
\begin{equation}\label{eq:3.7}
              \|Te\|_2/\sqrt{\tau(e)}\le \operatorname{per}(A)-DW/20,\qquad
                 W=\sum_{i<j}|A'_{ij}|^2.
\end{equation}
\end{proposition}

\begin{proof}
It suffices first to use the correlation matrix \(A'\). Put \(X=|A'|^{\circ2}\) and \(M_{ij}=\operatorname{per}X(i\mid j)\). Write \(T_{A'}=\sum_s\overline{A'_s}s\). For fixed \(i,j\), the permutations sending \(i\) to \(j\) lie in distinct cosets \(sN\), since \(N\) acts freely. The vectors \(se\) are orthogonal between these cosets. Splitting by \(s(i)=j\), then using the triangle inequality, averaging over \(i\), and applying AM--GM gives
\[
 \|T_{A'}e\|_2/\sqrt{\tau(e)}
 \le \min_i\sum_j\sqrt{X_{ij}M_{ij}}
 \le \tfrac1{10}\left(5+2W+\sum_{ij}M_{ij}\right).
\]
The 81-square identity for \(D^2(20\operatorname{per}A'-10-5W-2\sum_{ij}M_{ij})\) in Appendix~\ref{sec:A} gives \eqref{eq:3.7} after restoring the factor \(D\).
\end{proof}

\subsubsection{Completion of the affine case}\label{sec:3.5.3}

\begin{proposition}[transitive affine actions]\label{proposition:3.9}
The generalized quadratic inequality holds for every complex Hermitian PSD matrix of order five, every \(N\le H\le F\), and every irreducible character of \(H\), including simultaneous relabelings.
\end{proposition}

\begin{proof}
A character trivial on \(N\) has \(e\le p_0\). Proposition~\ref{proposition:3.7} gives \(0\preceq eTe\preceq \operatorname{per}(A)e\), hence \(\tau((eTe)^2)\le \operatorname{per}(A)^2\tau(e)\).

Write \(H=N\rtimes M\), where \(M\cong H/N\le\mathbb F_5^\times\). The stabilizer in \(M\) of each nontrivial character of \(N\) is trivial. Its induced character on \(H\) is irreducible: its restriction to \(N\) is the sum of the distinct conjugate characters in one \(M\)-orbit, so Frobenius reciprocity gives self-inner-product one. Its projector is the sum of their character idempotents in \(\mathbb C[N]\), since the induced character vanishes off \(N\). These induced characters, together with the characters lifted from \(M\), exhaust the irreducible characters: their degree squares sum to \(|M|+(4/|M|)|M|^2=5|M|=|H|\).

For the induced characters, Proposition~\ref{proposition:3.8} and projection contraction give
\[
 \frac{\|eTe\|_2}{\sqrt{\tau(e)}}\le
 \frac{\|Te\|_2}{\sqrt{\tau(e)}}\le \operatorname{per}(A)-DW/20\le \operatorname{per}(A).
\]
The zero-diagonal case is immediate. This covers the four nontrivial characters of \(N\), the two degree-two characters of \(D_{10}\), and the degree-four character of \(F\), in addition to the characters trivial on \(N\). Lemma~\ref{lemma:3.1} supplies all relabelings, completing the ten transitive affine orbits.
\end{proof}

\subsection{The symmetric and alternating groups}\label{sec:3.6}

\subsubsection{The symmetric group}\label{sec:3.6.1}

For \(H=S_n\) and \(n\le5\), the self-form was proved in \cite[Theorem~4.1]{ref5}. Proposition~\ref{proposition:2.3} identifies it with the full-group case of \eqref{eq:1.3}, and Proposition~\ref{proposition:1.3} gives the equivalent mixed upper bound. Together with Proposition~\ref{proposition:1.2}, this proves both bounds in Theorem~\ref{theorem:1} for \(H=S_n\).

\subsubsection{The alternating group}\label{sec:3.6.2}

\begin{proposition}\label{proposition:3.10}
The generalized quadratic inequality holds for every complex Hermitian PSD matrix of order five and every irreducible character of \(A_5\).
\end{proposition}

The trivial, degree-four and degree-five characters of \(A_5\) follow by restriction from the full-group theorem. The remaining pair has values involving \(\sqrt5\), which we bound by interpolation between two certified rational endpoints.

\begin{proof}[\normalfont\bfseries Proof of Proposition~\ref*{proposition:3.10}]
We treat the characters of degrees 1, 4 and 5 first, and then the two degree-three characters.

\paragraph*{Degrees 1, 4, and 5.} Under restriction to \(A_5\), the transpose pairs \(5/11111,\ 41/2111,\ 32/221\) give respectively the trivial, degree-four and degree-five characters. If \(\psi\) is the restriction of \(\chi_\lambda\) for one of these pairs, its projector is the sum of the two corresponding full-group central projectors. Their traces are equal, so \eqref{eq:3.1} gives
\[
 C_{A_5,\psi}(A)=\frac12\left(C_{S_5,\chi_\lambda}(A)
       +C_{S_5,\chi_{\lambda^{\mathsf T}}}(A)\right)
       \le\operatorname{per}(A)^2
\]
by \cite[Theorem~4.1]{ref5}, where \(\lambda^{\mathsf T}\) denotes the transpose partition. 

\paragraph*{The two degree-three characters.} These are exchanged by odd relabeling. Let \(c_5=(1\,2\,3\,4\,5)\), and list its \(A_5\) conjugacy class first among the five-cycle classes. Define
\[
 \chi_+(c_5)=\frac{1-\sqrt5}{2},\qquad
 \chi_-(c_5)=\frac{1+\sqrt5}{2}.
\]
In the class order identity, double transposition, three-cycle, the class of \(c_5\), and the other five-cycle class, the values of \(\chi_\pm\) are
\[
        3,\ -1,\ 0,\ (1\mp\sqrt5)/2,\ (1\pm\sqrt5)/2 .
\]
Apply the real-character kernel \(K_\chi\) of Section~\ref{sec:3.4.2} with \(h=60\), reducing \((\sqrt5)^2=5\), and write
\[
 C_{A_5,\chi_\pm}(A)=U\pm\sqrt5\,V
\]
for rational polynomials \(U,V\) in the monomials. This fixes the convention used by the stored certificate \eqref{eq:3.8}. Put \(m_{\mathrm{tr}}=\sum_{t\text{ a transposition}}A_t\ge0\). By Lemma~\ref{lemma:3.1}, an odd relabeling exchanges the two characters, and hence changes the sign of \(V\) while leaving \(U\), \(\operatorname{per}(A)\), and \(m_{\mathrm{tr}}\) invariant. The 116-square certificate establishes
\begin{equation}\label{eq:3.8}
                       120\big(\operatorname{per}(A)^2-U-\tfrac94 V-\operatorname{per}(A)m_{\mathrm{tr}}/10\big)\ge0.
\end{equation}
Odd relabeling supplies the other endpoint. Since \(\sqrt5<9/4\), both \(U+\sqrt5V\) and \(U-\sqrt5V\) are convex combinations of \(U+9V/4\) and \(U-9V/4\). Thus \(C_{A_5,\chi_\pm}(A)\le \operatorname{per}(A)^2-\operatorname{per}(A)m_{\mathrm{tr}}/10\) for both characters, proving the proposition.
\end{proof}

\subsection{Completion of the proof}\label{sec:3.7}

\begin{proof}[\normalfont\bfseries Proof of Theorem~\ref*{theorem:1}]
Section~\ref{sec:3.2} proves all cases \(n\le4\). At order five, Lemma~\ref{lemma:3.2} puts every embedded subgroup into exactly one of four action cases. Proposition~\ref{proposition:3.3} proves the case of a fixed label. Proposition~\ref{proposition:3.6} proves the triple-and-pair case. Propositions~\ref{proposition:3.7}--\ref{proposition:3.9} prove the transitive affine case for characters whose restrictions to the translation subgroup are trivial or nontrivial. The \(S_5\) case is \cite[Theorem~4.1]{ref5}, and Proposition~\ref{proposition:3.10} proves the \(A_5\) case. Lemma~\ref{lemma:3.1} transports each result to the given labels and character. The zero-diagonal observation, diagonal rescaling, and continuity from Section~\ref{sec:3.1} include every singular or unnormalized PSD matrix. These cases prove the self-form for every matrix, embedding, and character in Theorem~\ref{theorem:1}. Proposition~\ref{proposition:1.3} gives the mixed upper bound, and Proposition~\ref{proposition:1.2} gives the determinant lower bound.
\end{proof}

\appendix
\section{Exact polynomial certificates}\label{sec:A}

\subsection{What a certificate proves}\label{sec:A.1}

Use 25 commuting formal variables \(A_{ij}\), \(1\le i,j\le5\), treating \(A_{ij}\) and \(A_{ji}\) as distinct variables when \(i\ne j\). A directed monomial is a monomial in these variables. The involution star exchanges \(A_{ij}\) and \(A_{ji}\) and conjugates scalar coefficients. For a finite relabeling group \(G_0\le S_5\) and a polynomial \(p\), define
\[
 (\mathcal R_{G_0}p)(A)=\frac1{2|G_0|}
   \sum_{g\in G_0}\left[p(A^g)+p\big((A^g)^{\mathsf T}\big)\right],
 \qquad A^g_{ij}=A_{g^{-1}(i),g^{-1}(j)}.
\]
This uses the convention of Lemma~\ref{lemma:3.1}. Transpose means the formal substitution \(A_{ij}\mapsto A_{ji}\). For each certificate term \(b\), let \(\mathcal S_b\) be the stored finite list of principal index sets, with repetitions retained. Every certificate in the supplement described in Section A.3 is an exact identity
\[
 \Phi(A)=\sum_b v_b\,\mathcal R_{G_0}
 \left[\left(\prod_{S\in\mathcal S_b}\det A[S]\right)f_b^*f_b\right],
 \qquad v_b\in\mathbb Q_{>0}.
\]
The product runs over occurrences in the list, retaining multiplicities. Each \(f_b\) is an explicitly stored polynomial with integer coefficients. All principal determinants are nonnegative on Hermitian PSD inputs, and \(f_b^*f_b=|f_b|^2\) there. Relabeling and transpose preserve the PSD cone. An exact coefficient identity of this form therefore proves \(\Phi(A)\ge0\) for every such input, including singular inputs.

All targets have degree two in each row and in each column. In \eqref{eq:3.4}, the \(B_\epsilon\) term, expressed using the correlation normalization \(A'\), is made homogeneous by expanding it and supplying each missing row degree with the corresponding diagonal entry. Row and column deficits agree term by term. This is precisely its value after multiplying by \(D^2\) under positive diagonal normalization. The same convention applies to the cyclic target below. The stored polynomials use the original entries, with no divisions by diagonal entries.

Table~\ref{table:3} lists the eleven targets. Write \(\Delta=\det A\), \(m_{\mathrm{tr}}=\sum_{t\text{ a transposition}}A_t\), and use the quantities defined in Sections~\ref{sec:3.4}--\ref{sec:3.6}. The entries in the last column are the file stems of the corresponding \nolinkurl{data/*.json} files inside the archive. For the two common projection bounds of Lemma~\ref{lemma:3.5}, \(\Phi_\epsilon\) denotes the complete left side of \eqref{eq:3.4}. For the cyclic target put
\[
 \Phi_{\rm cyc}=D^2\left(20\operatorname{per}A'-10-5W-2\sum_{ij}M_{ij}\right).
\]

\begingroup\small\setlength{\tabcolsep}{4pt}
\setlength{\tablewidth}{\dimexpr\linewidth-6\tabcolsep\relax}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.37\tablewidth}>{\raggedright\arraybackslash}p{0.11\tablewidth}>{\raggedright\arraybackslash}p{0.11\tablewidth}>{\raggedright\arraybackslash}p{0.41\tablewidth}@{}}
\caption{The eleven order-five certificate targets.}\label{table:3} \\
\toprule
Target polynomial & Group & Squares & Certificate name \\
\midrule\endfirsthead
\toprule
Target polynomial & Group & Squares & Certificate name \\
\midrule\endhead
\(\operatorname{per}(A)(5\operatorname{per}(A)+\Delta-6a)\) & \(F\) & 223 & \nolinkurl{translations-32-trace} \\
\(6\operatorname{per}(A)(\operatorname{per}(A)-m)\) & \(F\) & 223 & \nolinkurl{translations-221-trace} \\
\(5\operatorname{per}(A)(2\operatorname{per}(A)-\operatorname{tr}R)\) & \(F\) & 223 & \nolinkurl{translations-311-trace} \\
\(50\det(\operatorname{per}(A)I_2-R)\) & \(F\) & 220 & \nolinkurl{translations-311-det} \\
\(\Phi_{+1}\) & \(Y\) & 406 & \nolinkurl{joint-cubic-physical-plus} \\
\(\Phi_{-1}\) & \(Y\) & 410 & \nolinkurl{joint-cubic-split-minus} \\
\(12(\operatorname{per}(A)^2-C_{Y,(-,-)})\) & \(Y\) & 410 & \nolinkurl{linear-sign-sign} \\
\(6(\operatorname{per}(A)^2-C_{Y^+,\text{common sign}})\) & \(Y\) & 410 & \nolinkurl{linear-parity} \\
\(12(\operatorname{per}(A)^2-C_{Y,(-,+)}-2bm_1)\) & \(Y\) & 406 & \nolinkurl{linear-sign-trivial-physical} \\
\(\Phi_{\rm cyc}\) & \(S_5\) & 81 & \nolinkurl{cyclic-reserve} \\
\(120(\operatorname{per}(A)^2-U-9V/4-\operatorname{per}(A)m_{\mathrm{tr}}/10)\) & \(A_5\) & 116 & \nolinkurl{alternating-split} \\
\bottomrule\end{longtable}\endgroup

In the penultimate row, \(M_{ij}=\operatorname{per}(|A'|^{\circ2})(i\mid j)\), as in Section~\ref{sec:3.5}. The \(m_{\mathrm{tr}}\) in the last row is the transposition mass. The symbols \(m,a\) in the first two rows are the unsigned and signed affine masses of \eqref{eq:3.6}. The symbols \(U,V\) in the last row are the rational polynomials in Section~\ref{sec:3.6}.

\subsection{Construction of the targets}\label{sec:A.2}

The verifier constructs the target polynomials from the definitions in the text. It does not read target coefficients supplied by the search that found the squares. Permutations are represented by their five images, and \(A_s\) is the product of the five corresponding formal entries. Permutation multiplication and inversion then construct each character kernel and each projected norm. The exterior entries use the oriented-pair sums \(w_1,w_2\) of Section~\ref{sec:3.5}. The cyclic target expands all complementary permanents. The split-alternating target uses the two characters in Section~\ref{sec:3.6}, performs multiplication in \(\mathbb Q(\sqrt5)\), and then substitutes the rational interpolation endpoint \(9/4\).

The coefficient checker expands every determinant and every \(f_b^*f_b\), clears the denominators of the positive weights, and compares the relabeling/transpose averages with the target. There are 6,210 directed monomials of row and column degree two at order five. They are exactly the distinct products \(A_s A_t\): a bipartite multigraph with all degrees two decomposes into two perfect matchings. Thus the comparison covers every possible coefficient of these targets. The number of relabeling/transpose orbits is 224 for \(F\), 411 for \(Y\), 82 for \(S_5\), and 117 for \(A_5\). The checker also rejects any certificate term outside the target monomial set and checks each coefficient within each orbit. These checks establish a formal polynomial identity, not only an equality on a family of test matrices.

\subsection{Standalone replay}\label{sec:A.3}

The supplement \nolinkurl{order-five-certificates-v1.pyz} is archived together with this paper on Zenodo at \url{https://doi.org/10.5281/zenodo.25072092}.

The archive contains all eleven certificates, the exact character data, and the verifier source. It is also an ordinary ZIP archive, so every input and program can be inspected by extracting it. Python 3.9 or later, with its standard library, suffices. From the directory containing the archive, run:

\begin{verbatim}
python order-five-certificates-v1.pyz
\end{verbatim}

Run without Python's \nolinkurl{-O} option: the verifier explicitly rejects optimized mode because its coefficient checks use assertions. A successful run ends with:

\begin{verbatim}
Verified all 11 identities on 6210 directed coefficients each.
\end{verbatim}

The archive has been replayed using exact integer and rational arithmetic.

\section*{Acknowledgments}

The proofs in this paper were developed by OpenAI's GPT models (Sol and Astra) and Anthropic's Claude Fable models under the author's guidance. The author has reviewed the resulting proof arguments. The author takes full responsibility for the contents of this paper.

\end{document}